\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,booktabs,needspace}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Counterexamples to Conjecture A of Maillot and R\"ossler over number fields},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Fp}{\mathbf F_p}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\B}{\mathrm B}
\newcommand{\LF}{\Lambda_F}
\newcommand{\GF}{\mathcal G_{F,d,\chi}}
\newcommand{\fr}[1]{\left\{#1\right\}}
\newcommand{\one}{\mathbf 1}
\newcommand{\et}{\'etale}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\per}{per}
\newcommand{\topchi}{\chi_{\mathrm{top}}}
\newcommand{\fil}{\mathcal F}
\newcommand{\res}{\operatorname{Res}}
\begin{document}
\lefthyphenmin=2
\righthyphenmin=3
\title[Conjecture A over number fields]{Counterexamples to Conjecture A of Maillot and R\"ossler over number fields}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address[Yutong Zhang and Yaoran Yang]{School of Mathematics, Sichuan University,
Chengdu, China}
\subjclass[2020]{Primary 14C15. Secondary 14C30, 11G15, 11R42}
\keywords{Determinant periods, complex multiplication, Artin motives,
cyclic covers, special values of Dirichlet $L$-functions}
\begin{abstract}
Let $F=\mathbb{Q}(\zeta_3)$. The nonconstant part of the Artin motive
of $F(\sqrt[3]{2})/F$ gives a counterexample to Conjecture A of
Maillot and R\"ossler. Its discrepancy is $-\frac13\log 2$, of order
three modulo $\log|F^\times|$. We also compute the discrepancy
for the elliptic curves $y^2=x^3+D$. For a fixed number field
containing the $d$th roots of unity and an odd character modulo $d$,
we classify the alternating discrepancies on the primitive eigenspaces
of automorphisms of order $d$ of smooth projective varieties.
Nonzero classes require conductor $4$ or an odd prime-power conductor
with faithful inducing character. Every class occurs on a smooth
geometrically connected projective curve. For $3\le d\le22$ the same
classification holds for individual pure motives of abelian type
with coefficients in $\mathbb{Q}(\zeta_d)$.
\end{abstract}
\maketitle

\section{The period relation and a cubic counterexample}\label{sec:intro}

Maillot and R\"ossler relate the determinant periods of a motive with
coefficients to the logarithmic derivative of an Artin $L$-function at
zero. In Conjecture~A of \cite[p.~729]{MR}, the ambiguity in the
periods depends on the field of definition. Over a number field $F$,
the subgroup
\[
  \LF=\log|F^\times|=\{\log|\alpha|:\alpha\in F^\times\}\subset\R
\]
need not be divisible. The resulting torsion in $\R/\LF$ already
affects the period relation in degree zero.

Let $E\subseteq F\subset\C$ be number fields. We assume that
$E/\Q$ is Galois and identify its embeddings with $G=\Gal(E/\Q)$.
Here $F$ and $E$ correspond to $Q_0$ and $Q$, respectively, in
\cite{MR}. Let $M$ be a homogeneous motive of weight $k$ over $F$
with coefficients in $E$. For $\sigma\in G$, take the $\sigma$-eigenspaces
for the $E$-action on $H_{\dR}(M/F)$ and $H_{\B}(M,\Q)\otimes_\Q F$.
Let $v_{\dR}$ and $v_{\B}$ be $F$-bases of their respective determinant
lines. Under the comparison isomorphism from de Rham to Betti cohomology,
write $v_{\dR}=p_\sigma v_{\B}$ with $p_\sigma\in\C^\times$. The
period and the first Hodge index of the determinant line are
\[
 P_\sigma(M)=p_\sigma F^\times\in\C^\times/F^\times,\qquad
 h_\sigma(M)=\sum_{p+q=k}p\dim_\C H^{p,q}(M)_\sigma .
\]

For an odd irreducible Artin character $\chi$ of $G$, put
$\Lambda_{F,\chi}=\sum_{\sigma\in G}\chi(\sigma)\LF$. We write
$[z]$ for the class of $z$ modulo this subgroup. In computations
we also write $P_\sigma(M)$ for any representative of the period.
Conjecture~A asserts that
\begin{equation}\label{eq:A}
 \Delta_\chi(M):=\sum_{\sigma\in G}\chi(\sigma)
 \left(\log|P_\sigma(M)|-\frac{L'(0,\chi)}{L(0,\chi)}h_\sigma(M)\right)
 =0\quad\text{in }\C/\Lambda_{F,\chi}.
\end{equation}
Changing the representatives changes the sum by an element of
$\Lambda_{F,\chi}$. We call its class the discrepancy. All characters used below are
one-dimensional. Write $\zeta_d=\exp(2\pi i/d)$.

\begin{theorem}\label{thm:cubic}
Let $F=E=\Q(\zeta_3)$, $t=\sqrt[3]{2}>0$ and $Y=\Spec F(t)$.
Let $\tau^*t=\zeta_3t$ and let $M$ be the complement of the constant
summand of $h^0(Y)$, with $\zeta_3$ acting by $\tau^*$.
For the nontrivial character $\chi$ of $\Gal(E/\Q)$,
$\Delta_\chi(M)$ is the class of $-\frac13\log 2$ and has exact
order three.
\end{theorem}

\begin{proof}
The polynomial $T^3-2$ is irreducible over $\Q$ and has no root
in the quadratic field $F$. It is therefore irreducible over $F$.
The projector
\[
  1-\tfrac13(1+\tau^*+(\tau^*)^2)
\]
cuts out $M$, on which $\tau^*$ satisfies the third cyclotomic
polynomial. Evaluation at the three embeddings $t\mapsto\zeta_3^j t$
over $F$, for $j=0,1,2$, gives the comparison map
\[
  t^a\longmapsto t^a(1,\zeta_3^a,\zeta_3^{2a}),\qquad a=1,2.
\]
The vector in parentheses is an $F$-basis of the corresponding Betti
eigenline. Both Hodge types are $(0,0)$, so the discrepancy is
$\log t-\log(t^2)=-\frac13\log 2$ modulo $\LF$.
If this were $\log|\alpha|$ for $\alpha\in F^\times$, then
$\alpha\bar\alpha=2^{-2/3}$ would be rational. This is impossible,
whereas $-\log 2\in\LF$.
\end{proof}

Theorem~\ref{thm:classification} determines all alternating discrepancies
for cyclic actions over a fixed $F$. The calculation uses the
Saito--Terasoma formula \cite{ST} in the compactly supported form of
Fres\'an \cite{Fr}. The pairing with the relative canonical cycle
relates the algebraic factors for different eigenspaces. Keeping this
pairing over $F$ allows us to compute their contribution to
\eqref{eq:A}. For individual motives of abelian type the corresponding
question reduces to an integral lattice of Hodge types
(Proposition~\ref{prop:abelian}).

\section{Extension of coefficients and elliptic curves}\label{sec:examples}

\subsection*{Extension of coefficients}
Let $E\subseteq E'\subseteq F$, with $E'/\Q$ Galois, and put $r=[E':E]$.
The character denoted by $\operatorname{Ind}_E^{E'}(\chi)$ in
\cite[Proposition~2.3]{MR} is the inflation
$\chi'(\sigma')=\chi(\sigma'|_E)$. Its Artin $L$-function equals that
of $\chi$. For every $\sigma'$ above $\sigma$, the identification
\[
 (H_{\B}(M,\Q)\otimes_E E')\otimes_{E',\sigma'}F
       \simeq H_{\B}(M,\Q)\otimes_{E,\sigma}F
\]
and the analogous identification of de Rham summands respect the
comparison and the Hodge filtration. Each $\sigma$ has $r$ extensions.
Repeating a summand in the sum of subgroups defining
$\Lambda_{F,\chi}$ leaves the subgroup unchanged. Hence
\[
 \Delta_{\chi'}(M\otimes_E E')=r\Delta_\chi(M)
          \quad\text{in }\C/\Lambda_{F,\chi}.
\]

Fix the base field $F=\Q(\zeta_9)$ and take $E=\Q(\zeta_3)$.
Construct $M$ over $F$ as in Theorem~\ref{thm:cubic}.
The nonnormal cubic field $\Q(t)$ cannot lie in the abelian
extension $F/\Q$. Since $\zeta_3\in F$, the polynomial $T^3-2$
is still irreducible over $F$. The discrepancy again has order three.
Indeed, $F$ is stable under complex conjugation, and
$\alpha\bar\alpha=2^{-2/3}=t/2$ would imply $t\in F$.
Now extend the coefficients to $E'=F$. Then $r=3$ and
\[
  \Delta_{\chi'}(M\otimes_E E')=[-\log 2]=0,\qquad
  \Delta_\chi(M)\ne0 .
\]
This disproves the reverse implication for Conjecture~A in
\cite[Proposition~2.3, p.~735]{MR}. Multiplication by $r$ has a
nontrivial kernel in this quotient.

This class vanishes both over $\overline{\Q}$ and upon allowing rational
linear combinations of logarithms. The usual Gross--Deligne relation
over $\overline{\Q}$ thus loses this torsion, as do the versions of
Conjecture~B in \cite[Theorems~1 and~2]{MR}, whose coefficient fields
contain $\Q$. We use the ordinary
absolute value in Conjecture~A throughout. Fres\'an
\cite[Remark~2.4, footnote~5]{Fr} identifies the square in the printed
statement of Conjecture~B as a misprint. Doubling the logarithms in
Theorem~\ref{thm:cubic} would still give a class of order three.

\subsection*{Elliptic curves with complex multiplication}
\begin{proposition}\label{prop:elliptic}
Let $F=E=\Q(\zeta_3)$ and $\chi=\chi_{-3}$. For $D\in F^\times$,
let $C_D$ be the smooth projective model of $y^2=x^3+D$.
Let $\zeta_3$ act on $h^1(C_D)$ by pullback under
$(x,y)\mapsto(\zeta_3x,y)$. Then
\begin{equation}\label{eq:ell}
 \Delta_\chi(h^1(C_D))=\left[\frac13\log\frac{16}{|D|}\right]
          \quad\text{in }\C/\LF .
\end{equation}
Conjecture~A holds for this motive if and only if
$256/N_{F/\Q}(D)\in(\Q^\times)^3$. For $D\in\Q^\times$ this amounts
to $D\in2(\Q^\times)^3$. In particular $C_1$ gives a counterexample
and $C_2$ satisfies the relation.
\end{proposition}

\begin{proof}
Index the two eigenspaces by $a=1,2$ according to the eigenvalue
$\zeta_3^a$. The differential $\omega=dx/y$ spans the holomorphic
line with $a=1$, so $(h_1,h_2)=(1,0)$. Cup product pairs the lines
perfectly into $H^2(C_D)$, whose period is $2\pi i$ modulo $F^\times$.
Thus $P_1P_2\in 2\pi i F^\times$.

Integrate over the real locus $C_1(\R)$, oriented so that the integral
is positive. Splitting at zero and substituting $-x^3$ and $x^3$
on the two intervals gives
\begin{align*}
 \Omega&=2\int_{-1}^\infty\frac{dx}{\sqrt{x^3+1}}\\
 &=\frac23\left(\mathrm B(\tfrac13,\tfrac12)+
                 \mathrm B(\tfrac13,\tfrac16)\right)
   =2^{2/3}\frac{\Gamma(1/3)^2}{\Gamma(2/3)} .
\end{align*}
Here $\mathrm B$ is the beta function. Reflection gives
$\mathrm B(1/3,1/6)=2\mathrm B(1/3,1/2)$, and the last equality
follows by duplication. Choose $\beta^3=D$ and $\eta^2=D$.
The complex isomorphism $(X,Y)\mapsto(\beta X,\eta Y)$ from $C_1$
to $C_D$ pulls $\omega$ back to $(\beta/\eta)\,dX/Y$. The image of
$C_1(\R)$ is an integral cycle. A Betti $F$-basis of the first line
takes a value in $F^\times$ on this cycle, since the integral is
nonzero. Thus $|P_1|\equiv |D|^{-1/6}\Omega\bmod |F^\times|$.

Write $A_0=\log(\Gamma(1/3)/\Gamma(2/3))$. From the product of
the two periods and the identity $\Gamma(1/3)\Gamma(2/3)=2\pi/\sqrt3$
we obtain
\[
 \log|P_1/P_2|\equiv 3A_0-\tfrac12\log 3+
               \tfrac13\log(16/|D|)\pmod{\LF}.
\]
For $L(s)=L(s,\chi_{-3})$, the Hurwitz zeta formula
$L(s)=3^{-s}(\zeta(s,1/3)-\zeta(s,2/3))$ gives $L(0)=1/3$ and
$L'(0)/L(0)=3A_0-\log 3$. Since $|1-\zeta_3|=\sqrt3$, subtraction
gives \eqref{eq:ell}.

Write $N=N_{F/\Q}$ and $r=(256/N(D))^{1/3}>0$. By squaring absolute
values, the class in \eqref{eq:ell} vanishes exactly when
$r\in N(F^\times)$. This implies $r\in\Q$, and conversely if
$r\in\Q$ then $N(16/(Dr))=r$. For rational $D$ the criterion becomes
$(16/D)^2\in(\Q^\times)^3$. Squaring is invertible modulo cubes,
and $16=2\cdot 2^3$.
\end{proof}

\section{The possible discrepancies for cyclic actions}\label{sec:classification}

Fix $d\ge3$ and a number field $F\subset\C$ containing $E=\Q(\zeta_d)$.
Put $G_n=(\Z/n\Z)^\times$ and use least positive representatives
for its elements. Let $X$ be a smooth projective variety over $F$, and let
$g$ be an $F$-automorphism of order $d$. On the sum of the eigenspaces
of $g^*$ with primitive $d$th roots of unity as eigenvalues, $E$ acts
by $\zeta_d\mapsto g^*$. The subscript $u\in G_d$ denotes the
$\zeta_d^u$-eigenspace. With $\fil$ the Hodge filtration, put
\[
 P_u=\prod_j P_u(H^j(X))^{(-1)^j},\qquad
 h_u=\sum_{j,p}(-1)^jp\dim_\C\Gr^p_{\fil}H^j(X(\C),\C)_u .
\]
An empty determinant has period $1$.

Let $\chi$ be an odd character of $G_d$ of conductor $f$, induced by
the primitive character $\psi$ of $G_f$. The Artin $L$-function
$L(s)=L(s,\psi)$ includes all Euler factors at primes away from $f$.
The functional equation and Dirichlet's nonvanishing theorem give
$L(0)\ne0$. Set
\[
 R=\Z[\chi(G_d)],\qquad B=-L(0)=\frac1f\sum_{u\in G_f}u\psi(u).
\]
Since the character values form a multiplicative group, their
$\Z$-span is $R$. Thus $\Lambda_{F,\chi}=R\LF$, the additive group
of finite sums of products of elements of $R$ and $\LF$.
Write $[z]$ for the image of $z$ in $\C/R\LF$ and put
\begin{equation}\label{eq:alt}
 \delta(X,g)=\left[\sum_{u\in G_d}\chi(u)
     \left(\log|P_u|-\frac{L'(0)}{L(0)}h_u\right)\right].
\end{equation}
Let $\GF$ be the set of these classes as $(X,g)$ varies.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:classification}
One has $\GF=\{0\}$ unless $f=4$ or $f$ is an odd prime
power with $\psi$ faithful on $G_f$. In these exceptional cases
let $p$ be the unique prime dividing $f$, and set
\[
 S=\{q\text{ prime}:q\mid d,\ q\ne p,\ q\equiv1\pmod p\}.
\]
Then
\[
 \GF=
 \begin{cases}
   [B\LF], & S=\varnothing,\\
   \langle[B\log q]\rangle, & S=\{q\},\\
   0, & |S|\ge2 .
 \end{cases}
\]
Here $[B\LF]=\{[B\lambda]:\lambda\in\LF\}$.
Every class occurs on a smooth geometrically connected projective
curve over $F$.
\end{theorem}

For such a curve the action on $H^0$ and $H^2$ is trivial, so
$\delta$ is the negative of the discrepancy on the primitive part of
$H^1$. In higher dimension the theorem concerns the alternating sum.
Proposition~\ref{prop:nonzero} gives the nonvanishing criterion in the
case $S=\{q\}$.

\section{Determinant periods and the Hodge filtration}\label{sec:geom}

\subsection*{The free locus}
Let $V\subset X$ be the open set where $\langle g\rangle$ acts freely.
Its complement is the union of the fixed loci of $g^j$, $1\le j<d$.
Every intersection of a nonempty family of these loci is stable under
$g$, and some $g^j$ with $1\le j<d$ acts on it as the identity.
A primitive eigenvalue cannot occur in its cohomology. The
Mayer--Vietoris sequence for closed unions gives the same assertion for
$X\setminus V$. Applying the idempotent
\[
 e_u=\frac1d\sum_{j=0}^{d-1}\zeta_d^{-uj}(g^*)^j
\]
to the localization sequence now gives
$H^j_c(V)_u\simeq H^j(X)_u$ for $u\in G_d$. These isomorphisms
respect both $F$-structures and the Hodge filtration. If $V$ is empty
then $\delta=0$.

The quotient $\pi:V\to U=V/\langle g\rangle$ is a finite \et{}
cyclic torsor. Choose a smooth projective compactification $Z/F$ of
$U$ with simple normal crossings boundary $D$, by resolution of
singularities in characteristic zero. We can work on each connected
component of $U$ over $F$, multiplying the periods and adding the
Hodge indices. Let $n=\dim U$ on the component in question.

For $v\in\Z/d\Z$, represented by $0\le v<d$, let $\mathcal M_v$ be the $e_v$-summand of
$\pi_*\one$, with its flat line bundle, its Betti local system over $F$,
and their comparison. Here $e_v$ is defined by the same sum as $e_u$.
Since $\pi$ is finite \et{}, the de Rham complex on $V$ pushes forward
to the complex on $U$ with coefficients in $\pi_*\one$.
The identification holds with compact supports as well, by properness
and duality. In each geometric fiber, multiplication of functions on
the torsor identifies the tensor product of two eigenlines with the
line for the product character. These identifications preserve the
connections and comparison maps. Thus
\[
 \mathcal M_v\simeq\mathcal M_1^{\otimes v},\qquad
 \mathcal M_1^{\otimes d}\simeq\one .
\]

\subsection*{The boundary terms}
Index the geometric irreducible components of $D$ by $i$.
Put $D_i^\circ=D_i\setminus\bigcup_{j\ne i}D_j$ and
$c_i=\topchi(D_i^\circ(\C))$. Let $a_i/d$, with $0\le a_i<d$,
be the residue of the Deligne extension of $\mathcal M_1$ along $D_i$
with residues in $[0,1)$. The denominators divide $d$ by the tensor
identity above. Write $\fr{x}=x-\lfloor x\rfloor$.

\begin{proposition}\label{prop:comparison}
There are $C,\rho\in\C^\times$ with $\rho^d\in F^\times$ and an
integer $H$, all independent of $u\in G_d$, such that
\begin{align}
 P_u&=C\rho^u\prod_{i:a_i\ne0}
       \Gamma\!\left(\fr{ua_i/d}\right)^{-c_i}
                    &&\text{in }\C^\times/F^\times,\label{eq:period}\\
 h_u&=H+\sum_{i:a_i\ne0}c_i\fr{ua_i/d}.\label{eq:hodge}
\end{align}
\end{proposition}

\begin{proof}
Apply the compactly supported period formula of Saito and Terasoma
\cite{ST} as stated in \cite[Proposition~3.1 and Theorem~3.2]{Fr}.
Taking both fields in that formula to be $F$ gives the quotient
$\C^\times/F^\times$. Let $C$ represent $\per_c(\one_U)$ and let
$\rho$ represent the pairing $(\mathcal M_1,c_{Z\bmod D})$ with the
relative canonical cycle. Bilinearity gives
\[
  (\mathcal M_u,c_{Z\bmod D})=\rho^u,\qquad
  \rho^d=1\quad\text{in }\C^\times/F^\times .
\]
In particular, a single choice of $\rho$ works for all $u$.

Write $\mathcal L_v$ for the Deligne extension of the flat bundle of
$\mathcal M_v$ with residues $\fr{va_i/d}$ in $[0,1)$.
For $u\in G_d$ the small extension
$\mathcal L_u(-\sum_{a_i=0}D_i)$ has residues in $(0,1]$.
The zero residues have become $1$ and contribute $\Gamma(1)=1$.
The gamma factor enters with exponent $-1$ for compact supports.
The norm in its definition counts each geometric component once
\cite[Sect.~3.4]{Fr}, so splitting the indices over $\C$ entails no
extension of the field of periods. This proves \eqref{eq:period}.

We give the Hodge calculation with the same boundary indices,
following \cite[Sect.~4.6]{Fr}. If $n=0$, then $h_u=0$ and $D$ is empty.
Assume $n\ge1$ and work over $\C$ for this calculation. Put
$W=\Omega_Z^1(\log D)$ and
\[
 w_v=\sum_{j,p}(-1)^j p\dim_\C\Gr^p_{\fil} H^j(V(\C),\C)_v .
\]
The logarithmic Hodge theorem for unitary local systems
\cite{Ti} and compatibility with the eigenspace decomposition
\cite[Lemma~8.1(b)]{Bu} identify
\[
 \Gr^p_{\fil} H^{p+q}(V(\C),\C)_v
      \simeq H^q(Z,\mathcal L_v\otimes\wedge^p W).
\]
For a disconnected cover of a connected complex component of $U$,
apply this statement to a component of the cover with its stabilizer.
The cohomology of the whole cover is induced from that component,
and the $v$-eigenspace is the eigenspace for the restricted character.
Consequently
\[
 w_v=\sum_p(-1)^pp\,\chi(Z,\mathcal L_v\otimes\wedge^p W),\qquad
 c_1(\mathcal L_v)=-\sum_i\fr{va_i/d}[D_i].
\]
For the second identity, the trivialization of
$\mathcal M_v^{\otimes d}$ on $U$ extends to an isomorphism
\[
 \mathcal L_v^{\otimes d}\simeq
 \mathcal O_Z\left(-\sum_i d\fr{va_i/d}D_i\right)
\]
since the residues of the tensor power are $d\fr{va_i/d}$.

For the Chern roots $x_j$ of $W$, differentiation of
$\prod_j(1-te^{x_j})$ at $t=1$ gives
\[
 \sum_p(-1)^pp\,\ch(\wedge^p W)
      =(-1)^n c_{n-1}(W)+\text{terms of codimension at least }n .
\]
Since $\mathcal L_0=\mathcal O_Z$, Hirzebruch--Riemann--Roch expresses
$w_v-w_0$ as the integral of this sum times
$(\ch(\mathcal L_v)-1)\td(T_Z)$. Only the product of the displayed
Chern class with $c_1(\mathcal L_v)$ contributes. The residue sequence
\[
 0\longrightarrow\Omega^1_{D_i}(\log(D_i\setminus D_i^\circ))
 \longrightarrow W|_{D_i}\xrightarrow{\res_{D_i}}\mathcal O_{D_i}
 \longrightarrow0
\]
and logarithmic Gauss--Bonnet give
$\int_{D_i}c_{n-1}(W|_{D_i})=(-1)^{n-1}c_i$.
It follows that $w_v-w_0=\sum_i c_i\fr{va_i/d}$.

Each rank-one local system on $U$ has Euler characteristic
$\topchi(U(\C))$. Poincar\'e duality gives
$H^j_c(V)_u\simeq H^{2n-j}(V)_{-u}^{\vee}(-n)$, so that
\[
 h_u=n\topchi(U(\C))-w_{-u}.
\]
For $u\in G_d$, the fraction $ua_i/d$ is integral precisely when
$a_i=0$. Using $\fr{-x}=1-\fr{x}$ for nonintegral $x$ gives
\eqref{eq:hodge} with
$H=n\topchi(U(\C))-w_0-\sum_{a_i\ne0}c_i$.
\end{proof}

\section{Character sums and Euler factors}\label{sec:char}

For $f\mid n\mid d$ set $r_n=\varphi(d)/\varphi(n)$ and define
\[
 E_n(s)=\prod_{\substack{\ell\mid n\\\ell\nmid f}}
                 (1-\psi(\ell)\ell^{-s}),\qquad L_n(s)=L(s)E_n(s).
\]
The index $\ell$ always runs over primes. Write $E_n=E_n(0)$
and $E'_n=E'_n(0)$. For $a_i\ne0$ write $a_i/d=b_i/n_i$ in lowest
terms and put $x=\rho^d\in F^\times$ as in
Proposition~\ref{prop:comparison}.

\begin{proposition}\label{prop:sum}
In $\C/R\LF$ the alternating discrepancy is
\begin{equation}\label{eq:sum}
 \begin{split}
 \delta(X,g)={}&\big[B E_d\log|x|\big]\\
 &+\left[B\!\!\sum_{\substack{i:a_i\ne0\\ f\mid n_i}}
 c_i r_{n_i}\psi(b_i)^{-1}
       \big(E_{n_i}\log n_i+E'_{n_i}\big)\right].
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
The constants in \eqref{eq:period} and \eqref{eq:hodge} disappear
because $\sum_u\chi(u)=0$. For $n\mid d$ the reduction $G_d\to G_n$
is surjective by the Chinese remainder theorem. If $f\nmid n$,
$\chi$ is nontrivial on the kernel, so its sum on each fiber is zero.
If $f\mid n$, denote the induced character modulo $n$ by $\psi_n$.
For a unit $b$ modulo $n$ and a function $A$ on $(0,1)$,
\[
 \sum_{u\in G_d}\chi(u) A(\fr{ub/n})
   =r_n\psi(b)^{-1}\sum_{v\in G_n}\psi_n(v)A(v/n)
\]
by the change of variable $v=ub\bmod n$.

The Hurwitz zeta expansion
$L_n(s)=n^{-s}\sum_{v\in G_n}\psi_n(v)\zeta(s,v/n)$,
together with $\zeta(0,z)=1/2-z$ and
$\zeta'(0,z)=\log\Gamma(z)-\frac12\log(2\pi)$, gives
\begin{align*}
 \sum_{v\in G_n}\psi_n(v)\frac vn&=-L_n(0),\\
 \sum_{v\in G_n}\psi_n(v)\log\Gamma(v/n)&=L'_n(0)+L_n(0)\log n .
\end{align*}
Taking $n=d$ in the first identity gives
$\sum_u u\chi(u)=dBE_d$. Thus $\rho$ contributes
$BE_d\log|x|$, and replacing $x$ by $xy^d$, $y\in F^\times$,
changes this term by an element of $R\LF$.

For a boundary component of denominator $n$ divisible by $f$, the
gamma term and the Hodge term combine, after removing the common
factor $c_i r_n\psi(b_i)^{-1}$, to give
\[
 -L'_n(0)-L_n(0)\log n+\frac{L'(0)}{L(0)}L_n(0)
     = B(E_n\log n+E'_n).
\]
The equality also holds when $E_n=0$.
\end{proof}

\section{The denominator and the upper bound}\label{sec:denom}

For the integrality of generalized Bernoulli numbers see Carlitz
\cite{Ca}. We give the degree-one calculation to determine the action
of $R$ on the class of $B$.

\begin{lemma}\label{lem:denom}
In $\Q(\chi)/R$ the class of $B$ is nonzero exactly in the exceptional
cases of Theorem~\ref{thm:classification}. It then has additive order
$p$, and for every $v$ prime to $f$,
\begin{equation}\label{eq:action}
 \psi(v)B\equiv v^{-1}B\pmod R,
\end{equation}
where $v^{-1}$ denotes any integer inverse of $v$ modulo $p$.
\end{lemma}

\begin{proof}
Permuting the summands of $fB$ by multiplication by $v$ gives
$(v\psi(v)-1)B\in R$. If $f$ has at least two distinct prime
divisors, fix $\ell^e\parallel f$. Primitivity makes the sum of
$\psi$ on each fiber of $G_f\to G_{\ell^e}$ zero. Reducing the
integer coefficient of each summand of $fB$ modulo $\ell^e$ gives
$fB\in\ell^eR$. Combining these divisibilities yields $B\in R$.

For $f=4$ one has $B=-1/2$. If $f=2^k$ with $k\ge3$, put
$N=2^{k-2}$. The units are $\pm5^j$ for $0\le j<N$.
The element $5^{N/2}$ generates the kernel of reduction modulo
$2^{k-1}$, so $\psi(5)^{N/2}=-1$. Oddness gives
\[
 2^k B\equiv 2\sum_{j=0}^{N-1}(5\psi(5))^j
   =2(1-5^{N/2})\sum_{j=0}^{N/2-1}(5\psi(5))^j\pmod{2^kR}.
\]
Successive squaring gives $v_2(5^{N/2}-1)=k-1$, hence $B\in R$.

Suppose $f=p^k$ with $p$ odd. If $\psi$ is not faithful, its kernel
contains $v\not\equiv1\pmod p$. Indeed, for $k>1$ the kernel of
reduction modulo $p$ is a cyclic $p$-group whose unique subgroup of
order $p$ is the kernel of reduction modulo $p^{k-1}$. Primitivity
excludes that subgroup from $\ker\psi$. For $k=1$ the assertion is
immediate. Now $(v-1)B$ and $p^kB$ lie in $R$, so $B\in R$.

If $\psi$ is faithful, choose a primitive root $t$ modulo $p^{k+1}$.
Set $N=\varphi(p^k)$ and $\xi=\psi(t)$, of order $N$. Then
$R=\Z[\xi]$ and
\[
 p^kB\equiv T:=\sum_{j=0}^{N-1}(t\xi)^j
            =\frac{t^N-1}{t\xi-1}\pmod{p^kR}.
\]
For $k>1$ put $m=N/p$. In the factorization
\[
 T=\left(\sum_{j=0}^{m-1}(t\xi)^j\right)
   \left(\sum_{a=0}^{p-1}(t^m\xi^m)^a\right)
\]
the second factor vanishes modulo $p^{k-1}R$, since
$t^m\equiv1\pmod{p^{k-1}}$ and $\xi^m$ has order $p$.
Thus $T\in p^{k-1}R$, also true for $k=1$, and $pB\in R$.

If $B\in R$, then $T/p^k\in R$. There is a homomorphism
$R\to\Fp$ taking $\xi$ to $t^{-1}\bmod p$. Indeed, this element
has order $p-1$, and
$\Phi_{(p-1)p^{k-1}}\equiv\Phi_{p-1}^{\varphi(p^{k-1})}\pmod p$
for the cyclotomic polynomials. Applying the homomorphism to
\[
  (t\xi-1)(T/p^k)=(t^N-1)/p^k
\]
gives zero on the left and a nonzero element on the right, since
$t$ has order $pN$ modulo $p^{k+1}$. This proves the assertion on
the order. The initial permutation identity now gives
\eqref{eq:action}, including the case $f=4$.
\end{proof}

\subsection*{The upper bound in Theorem~\ref{thm:classification}}
For $f\mid n\mid d$ the derivative is
\[
 E'_n=\sum_{\substack{\ell\mid n\\\ell\nmid f}}
   \psi(\ell)\log\ell
   \prod_{\substack{r\mid n,\ r\ {\rm prime}\\r\nmid f,\ r\ne\ell}}
                 (1-\psi(r)).
\]
All logarithms in \eqref{eq:sum} thus belong to $\LF$. If $B\in R$,
every term vanishes in the quotient. Otherwise the $R$-submodule
generated by $B\bmod R$ is the line $\Fp(B\bmod R)$.
On this line $1-\psi(\ell)$ acts by $1-\ell^{-1}$ for $\ell\nmid f$.
In particular it acts by zero precisely for $\ell\equiv1\pmod p$.

If $q\in S$ does not divide $n$, then $q-1$ divides $r_n$, so
$r_nB\in R$. It suffices to consider $n$ divisible by every $q\in S$.
For $|S|\ge2$, the product $E_n$ and each term of its derivative
retain a factor annihilating $B\bmod R$. The term involving $x$ also
vanishes. For $S=\{q\}$ only the derivative of the factor at $q$
can contribute, and the class belongs to $\langle[B\log q]\rangle$.
If $S=\varnothing$, all terms lie in $[B\LF]$, and $E_d$ acts by
a nonzero scalar on $\Fp(B\bmod R)$.

\section{Realization by cyclic covers}\label{sec:curves}

For $1\le a\le d-2$ and $b\in F^\times$, let $Y_{a,b}$ be the
smooth projective model of
\[
 y^d=b\,x(1-x)^a,\qquad g(x,y)=(x,\zeta_d y).
\]
Eisenstein's criterion at $x=0$ over $\overline F(x)$ gives
geometric irreducibility. The orders of $b\,x(1-x)^a$ at
$0,1,\infty$ are $1,a,-1-a$, all nonzero modulo $d$.
These are the only branch points. On their complement the
connection on the eigenline generated by $y$ is given by
\[
 \frac{dy}{y}=\frac1d\left(\frac{dx}{x}+a\,\frac{d(1-x)}{1-x}\right).
\]
The residue numerators in $[0,d)$ are $1,a,d-1-a$, with $c_i=1$
at each point.

For every $u\in G_d$ and every such $a,b$,
$\dim_\C H^1(Y_{a,b}(\C),\C)_u=1$. Indeed, the compactly supported
Euler characteristic of the rank-one local system on the thrice
punctured projective line is $-1$. By the free-locus calculation in
Section~\ref{sec:geom} this is the alternating dimension on the
projective curve, and neither $H^0$ nor $H^2$ has a primitive
eigenvalue.

\subsection*{Twists}
Choose $\beta^d=b$ and let
$\phi_\beta:Y_{a,1}\to Y_{a,b}$ be given by $(x,y)\mapsto(x,\beta y)$.
For $\sigma\in\Gal(\overline F/F)$ write $\sigma\beta=\zeta_d^j\beta$.
Then $\sigma(\phi_\beta)=g^j\circ\phi_\beta$. On the $u$-eigenspace
of de Rham cohomology the map $\beta^{-u}\phi_\beta^*$ is therefore
Galois invariant and descends to an $F$-isomorphism. Betti pullback
is defined over $\Q$ and commutes with $g^*$. Comparison on these
one-dimensional eigenspaces gives
\[
 \frac{P_u(H^1(Y_{a,b}))}{P_u(H^1(Y_{a,1}))}
     =\beta^u\quad\text{in }\C^\times/F^\times.
\]
The Hodge indices agree. Since $H^1$ enters the alternating product
with exponent $-1$, we obtain
\[
 \delta(Y_{a,b},g)-\delta(Y_{a,1},g)
       =[-BE_d\log|b|].
\]
If $B\notin R$ and $S=\varnothing$, take $a=1$. The right side
runs through $[B\LF]$ as $b$ varies because $E_d$ acts by a nonzero
scalar modulo $p$ on the line generated by $B\bmod R$. The upper
bound puts $\delta(Y_{1,1},g)$ in this same group, so the translates
give every class.

\subsection*{One prime in \texorpdfstring{$S$}{S}}
Suppose $B\notin R$ and $S=\{q\}$. Write $q^v\parallel d$ and take
$a=q^v-1$, $b=1$. Since $p\mid d$ and $p\ne q$, one has $q^v<d$.
At $1$ the numerator $q^v-1$ is divisible by $p$. The reduced
denominator $n$ has $v_p(n)<v_p(d)$. If $f\mid n$, then $p\mid n$
and $p\mid r_n$ by the formula for $\varphi$. At infinity the
numerator $d-q^v$ is divisible by $q^v$, so $q$ does not divide
the reduced denominator. Both terms vanish by Section~\ref{sec:denom}.

Only the point $0$ can contribute to \eqref{eq:sum}. It gives
\[
 \delta(Y_{q^v-1,1},g)=
 \left[B\psi(q)\log q
   \prod_{\substack{\ell\mid d\\\ell\ne p,q}}(1-\psi(\ell))\right].
\]
By \eqref{eq:action} the coefficient of $B\log q$ acts by a nonzero
scalar modulo $p$. Hence this class generates $\langle[B\log q]\rangle$.
For $r\in G_d$, the $u$-eigenspace for $(g^r)^*$ is the
$r^{-1}u$-eigenspace for $g^*$. Reindexing \eqref{eq:alt} multiplies
the discrepancy by $\chi(r)$. Since $G_d\to\Fp^\times$ is surjective,
\eqref{eq:action} gives every nonzero multiple of the generator.
In all cases $z\mapsto\zeta_dz$ on $\mathbf P^1$ realizes zero.
This completes the proof of Theorem~\ref{thm:classification}.
\hfill$\square$

\section{Orders of the classes}\label{sec:nonzero}

\begin{proposition}\label{prop:nonzero}
Suppose $B\notin R$. The map
\begin{equation}\label{eq:inject}
 \LF/p\LF\xrightarrow{\ \sim\ }[B\LF],
       \qquad \lambda\bmod p\LF\longmapsto[B\lambda]
\end{equation}
is an isomorphism. If $S=\varnothing$, the group $\GF$ has infinite
dimension over $\Fp$. If $S=\{q\}$, it has order $p$ when
$q^{1/p}\notin |F^\times|$ and is zero otherwise.
\end{proposition}

\begin{proof}
The map is well defined and surjective since $pB\in R$. Write
$R=\Z[\xi]$, where $\xi$ generates the group of character values,
and put $m=[\Q(\xi):\Q]$. In the power basis write
$pB=\sum_{j=0}^{m-1} b_j\xi^j$ with $b_j\in\Z$.
At least one $b_j$ is prime to $p$. If
$B\lambda=\sum_j\xi^j\lambda_j$ with $\lambda,\lambda_j\in\LF$,
then
\[
 \sum_{j=0}^{m-1}\xi^j(b_j\lambda-p\lambda_j)=0 .
\]
Choose a basis of the $\Q$-span of $\lambda,\lambda_0,\ldots,\lambda_{m-1}$
from this list. Its elements are logarithms of positive algebraic
numbers, since $|\alpha|^2=\alpha\bar\alpha$ for $\alpha\in F^\times$.
The basis remains $\Q$-linearly independent on adjoining $2\pi i$,
as its members are real. Baker's theorem \cite{Ba} makes the basis
linearly independent over $\overline{\Q}$. Expanding each parenthesis
in this basis and then using the $\Q$-linear independence of the
$\xi^j$ gives $b_j\lambda=p\lambda_j$ for all $j$.
B\'ezout's identity yields $\lambda\in p\LF$, proving \eqref{eq:inject}.

To prove infinite dimensionality, let $K$ be the normal closure of
$F$ in $\C$ and let $c$ be complex conjugation on $K$. By the
Chebotarev density theorem we may repeatedly choose a rational prime
splitting completely in $K$ and avoiding the supports of the principal
fractional ideals of all previously chosen elements and their conjugates.
Choose a prime $\mathfrak P$ above it. The restrictions of
$\mathfrak P$ and $c\mathfrak P$ to $F$ are distinct, since they
are already distinct on $\Q(\zeta_d)$, where $c\ne1$ and the
decomposition group is trivial. By weak approximation choose
$\alpha\in F^\times$ with valuations $1$ and $0$ at these two primes
of $F$, respectively. The homomorphism
\[
 \LF\longrightarrow\Z,\qquad
 \log|\beta|\longmapsto v_{\mathfrak P}(\beta\,c(\beta))
\]
is well defined because $\beta\,c(\beta)=|\beta|^2$ in $K$.
The ramification indices are one, so this homomorphism takes the
value $1$ on $\log|\alpha|$ and $0$ on every preceding logarithm.
Reduction modulo $p$ proves independence of the resulting classes.
Finally, $[B\log q]=0$ exactly when $\log q\in p\LF$, which is
equivalent to $q^{1/p}\in|F^\times|$.
\end{proof}

For $p=2$ and $S=\{q\}$ the quadratic Gauss sum in
$\Q(\zeta_q)\subset F$ has absolute value $\sqrt q$, so $\GF=0$.
For odd $p$ and $F=\Q(\zeta_d)$ the generator for $S=\{q\}$ is
nonzero. Otherwise complex conjugation would give $q^{2/p}\in F$,
hence $q^{1/p}\in F$ since $p$ is odd. The real field
$\Q(q^{1/p})$ is nonnormal by Eisenstein's criterion and the
existence of nonreal conjugates, contradicting the abelianity of
$F/\Q$.

For example, take $d=21$, $F=\Q(\zeta_{21})$ and the character
induced from $\chi_{-3}$. Then $B=-1/3$, $E_{21}=0$ and
$E'_{21}=\log 7$. The curve $y^{21}=x(1-x)^6$ of
Section~\ref{sec:curves} has discrepancy $[-\frac13\log 7]$ of
order three.

If $\GF\ne0$, replacing $R$ by $R[1/m]$ for a positive integer $m$
annihilates all discrepancies in \eqref{eq:alt} exactly when $p\mid m$.
Sufficiency follows from $pB\in R$. For necessity, clearing
denominators would annihilate a nonzero class of order $p$ by some
power of $m$.

\section{Individual motives of abelian type}\label{sec:abelian}

Keep $F,d,E,\chi$ as in Section~\ref{sec:classification}.
We work in the category of motives for absolute Hodge cycles, in
the tensor subcategory generated by abelian varieties and Artin
motives \cite[Definition~2.15 and Examples~2.16]{KO}. We use
\eqref{eq:A} for their realizations. In particular, this includes
the realization of a summand cut out by an algebraic projector
on the cohomology of an abelian variety.

\subsection*{The lattice of Hodge types}
Let
\[
 W_d=\{h:G_d\to\Z:h(u)+h(-u)\text{ is constant in }u\}.
\]
Write $A_a(u)=\fr{au/d}$ for $1\le a<d$ and let $J_d\subset W_d$
be generated over $\Z$ by $\one$ (the constant function $1$) and
\[
 T_a=\one-A_1-A_a+A_{a+1},\qquad 1\le a\le d-2 .
\]
In fact $T_a(u)=1$ if $A_1(u)+A_a(u)<1$ and $T_a(u)=0$ otherwise.
The sum cannot equal $1$, since that would imply $d\mid a+1$.
Thus $T_a(u)+T_a(-u)=1$.

Let $L_a$ be the primitive part of $h^1(Y_{a,1})$ for the action of
$g$. It is of abelian type by passage to the Jacobian and has
$E$-rank one by Section~\ref{sec:curves}. Its first Hodge index is
$T_a(u)$. Indeed, put
$D_a=A_1+A_a+A_{d-1-a}$. By \eqref{eq:hodge} and the sign of $H^1$,
the first index has the form $c-D_a(u)$ for a constant $c$.
Since $D_a(u)+D_a(-u)=3$, Hodge symmetry gives $2c-3=1$.
Hence $c=2$ and $2-D_a=T_a$.

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:abelian}
Let $M$ be a pure motive of abelian type over $F$ with coefficients
in $E$. Write $h(u)=h_u(M)$. For every positive integer $s$ such
that $sh\in J_d$ one has $s\Delta_\chi(M)\in\GF$.
If $J_d=W_d$, the set of discrepancies of all such $M$ equals $\GF$.
\end{proposition}

\begin{proof}
If $M$ has weight $k$ and $E$-rank $r$, Hodge symmetry gives
$h(u)+h(-u)=kr$. Form $N=\det_E M=\bigwedge_E^r M$ with the
Tannakian commutativity constraint, so its Betti realization is
the ordinary top exterior power. Its type at $u$ is $(h(u),h(-u))$
and its period is $P_u(M)$, as in \cite[Proposition~2.2]{MR}.
All tensor products below are over $E$.

Write $sh=b_0\one+\sum_{a=1}^{d-2}b_aT_a$ with $b_a\in\Z$.
Then
\[
 P=E(-1)^{\otimes b_0}\otimes
          \bigotimes_{a=1}^{d-2}L_a^{\otimes b_a}
\]
has the same Hodge type as $N^{\otimes s}$ at every embedding,
where negative powers denote tensor powers of the dual.
Thus $N^{\otimes s}\otimes P^\vee$ has type $(0,0)$ everywhere.
Over $\overline F$, Hodge realization on motives of abelian type
is fully faithful by Deligne's theorem on absolute Hodge cycles
\cite[Theorem~2.11]{De}. The rank-one object is therefore trivial
over $\overline F$. By \cite[Lemma~2.17(ii)]{KO} it descends as
an Artin motive $h(\theta)$ for a continuous character
$\theta:\Gal(\overline F/F)\to\mu(E)$.

\smallskip
\noindent\emph{The Artin period.}
Put $m=|\mu(E)|$, so $m=d$ if $d$ is even and $m=2d$ otherwise.
In either case $G_m\to G_d$ is an isomorphism and $\mu_m\subset F$.
Let $K=\overline F^{\ker\theta}$ and $G=\Gal(K/F)$.
Use the projector $|G|^{-1}\sum_{\gamma\in G}\theta(\gamma)^{-1}\gamma$
on $h^0(\Spec K)$ with coefficients in $E$, where $\gamma$ acts
on functions by the field automorphism. Hilbert's Theorem~90
gives $z\in K^\times$ with $\gamma z=\theta(\gamma)z$.
Then $z^m\in F^\times$. At the embedding indexed by $v\in G_m$,
evaluation at the $F$-embeddings of $K$ sends
\[
 z^v\longmapsto z^v\big(\theta(\gamma)^v\big)_{\gamma\in G}.
\]
This gives the period $z^v$ modulo $F^\times$
\cite[Lemma~2.4]{KO}. Applying the Hurwitz identity of
Section~\ref{sec:char} at modulus $m$, with $\chi$ inflated to $G_m$,
gives
\[
 \Delta_\chi(h(\theta))=[BE_m\log|z^m|],\qquad
 E_m=\prod_{\substack{\ell\mid m\\\ell\nmid f}}(1-\psi(\ell)).
\]
Indeed, that identity for $\psi_m$ only requires $f\mid m$.
This class is zero if $B\in R$. Otherwise every $q\in S$ divides
$m$, so for $S\ne\varnothing$ a factor of $E_m$ annihilates
$B\bmod R$. For $S=\varnothing$ the class belongs to $[B\LF]$
by \eqref{eq:action}. In all cases the Artin discrepancy lies in
$\GF$.

Discrepancies add under tensor products of rank-one objects.
The Tate factor contributes zero since $\sum_u\chi(u)=0$, and
$\Delta_\chi(L_a)=-\delta(Y_{a,1},g)$. Hence
\[
 s\Delta_\chi(M)=\Delta_\chi(h(\theta))
              -\sum_{a=1}^{d-2} b_a\delta(Y_{a,1},g)\in\GF .
\]
If $J_d=W_d$ we may take $s=1$ for every $M$. Conversely,
Section~\ref{sec:curves} realizes the negative of each nonzero
class on a curve. Its primitive $h^1$ gives the desired class,
and the unit motive $E(0)$ gives zero.
\end{proof}

\subsection*{Finite index}
The recurrence $A_{a+1}=T_a-\one+A_a+A_1$ and
$A_{d-1}=\one-A_1$ give
\[
 dA_1=(d-1)\one-\sum_{a=1}^{d-2}T_a.
\]
Thus $J_d\otimes\Q$ is spanned by $\one,A_1,\ldots,A_{d-1}$.
Translation by $G_d$ permutes the $A_a$, with indices taken modulo
$d$. For every odd character $\eta$ of $G_d$, with conductor $e$
and primitive character $\eta_0$, Section~\ref{sec:char} gives
\[
 \sum_{u\in G_d}\eta(u)A_{d/e}(u)
       =-\frac{\varphi(d)}{\varphi(e)}L(0,\eta_0)\ne0 .
\]
The nonvanishing follows from the functional equation and Dirichlet's
theorem at $1$. The translation-invariant span over $\C$ therefore
contains the $\eta^{-1}$-line for every odd $\eta$, by the character
projectors. Together with the constants these lines span
$W_d\otimes\C$. It follows that $W_d/J_d$ is finite. Its exponent
is a single choice of $s$ in Proposition~\ref{prop:abelian} for all
$M$. For the related construction with Fermat motives see
\cite[Sect.~4.2]{KO}.

\section{The integral lattice for small moduli}\label{sec:table}

\begin{corollary}\label{cor:small}
For $3\le d\le22$ one has $J_d=W_d$. Theorem~\ref{thm:classification}
therefore gives the full set of discrepancies for individual pure
motives of abelian type with coefficients in $\Q(\zeta_d)$ over $F$.
For a primitive odd $\chi$ in this range the period relation holds
for every such motive unless $d=4$ or $d$ is an odd prime power and
$\chi$ is faithful. In the exceptional cases the discrepancies span
an infinite-dimensional $\Fp$-vector space.
\end{corollary}

\begin{proof}
Let $U_d=\{u:1\le u<d/2,\ \gcd(u,d)=1\}$, in increasing order.
The common value of $h(u)+h(-u)$ followed by $(h(u))_{u\in U_d}$
gives integral coordinates on $W_d\simeq\Z^{1+|U_d|}$.
In these coordinates the constant column is $(2,1,\ldots,1)^t$.
The column for $T_a$ is
\[
 \left(1,\ \left(\one_{\{u+(au\bmod d)<d\}}\right)_{u\in U_d}\right)^t ,
\]
with residues in $\{0,\ldots,d-1\}$. The table gives the determinant
of the constant column followed by the indicated columns in order.
Here $1\!:\!r$ stands for $1,\ldots,r$.
\begin{center}
\begin{tabular}{@{}r l r @{\qquad\qquad} r l r@{}}
\toprule
$d$ & $a$ & $\det$ & $d$ & $a$ & $\det$\\
\midrule
3  & 1            &  1   &13& $1\!:\!6$      & $-1$\\
4  & 1            &  1   &14& 1,2,4          & $-1$\\
5  & 1,2          & $-1$ &15& 1,2,3,7        & 1\\
6  & 1            &  1   &16& 1,2,3,5        & 1\\
7  & 1,2,3        & $-1$ &17& $1\!:\!8$      & 1\\
8  & 1,2          & $-1$ &18& 1,2,3          & $-1$\\
9  & 1,2,4        & $-1$ &19& $1\!:\!9$      & 1\\
10 & 1,3          & $-1$ &20& 1,2,4,6        & $-1$\\
11 & $1\!:\!5$    &  1   &21& 1,2,4,5,6,10   & 1\\
12 & 1,2          & $-1$ &22& 1,2,3,4,7      & 1\\
\bottomrule
\end{tabular}
\end{center}
Each determinant is a unit in $\Z$, so the indicated columns form
a basis. Apply Proposition~\ref{prop:abelian}. For primitive $\chi$
one has $f=d$ and in the exceptional cases $S=\varnothing$,
so Proposition~\ref{prop:nonzero} gives the last assertion.
\end{proof}

For $d=23$ the determinant of the constant column and the columns
$T_1,\ldots,T_{11}$ is $-3$. Since
$A_{d-a}=\one-A_a$, one has $T_a=T_{d-1-a}$, so these columns
generate $J_{23}$. Consequently $[W_{23}:J_{23}]=3$.
Proposition~\ref{prop:abelian} gives $3\Delta_\chi(M)\in\GF$
in general at this modulus. The alternating classification in
Theorem~\ref{thm:classification} holds for every $d\ge3$.

\section*{Use of artificial intelligence}
\noindent GPT-6.3 Astra supplied the proof. The authors revised and formalized it.

\end{document}